\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.1in,textheight=9.05in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,64,106}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The simplex bound for coverings of the three-sphere},
  pdfauthor={Wren Aquila},pdfsubject={Discrete geometry},
  pdfkeywords={Spherical covering, tetrahedron, 600-cell, rotation group}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid \pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Bnd}{\mathcal N}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\FT}{Fejes T\'oth}
\newcommand{\Bor}{B\"or\"oczky}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[The simplex bound for coverings of the three-sphere]
  {The simplex bound for coverings of the three-sphere}
\author{Wren Aquila}
\date{December 2026}

\begin{document}
\begin{abstract}
We prove L.~\FT's simplex bound for coverings of the unit three-sphere
by congruent caps of radius $0<r<\pi/2$. Among tetrahedra contained
in such a cap, the regular inscribed tetrahedron uniquely minimises
the sum of the vertex solid angles divided by volume. We give a second
proof for $\sin^2 r\le3/20$. Equality in the covering bound occurs
precisely for the vertex sets of the regular 5-cell, 16-cell and 600-cell.
We prove that the regular covering density increases strictly with the
radius. Consequently the vertices of the 600-cell give the unique
thinnest covering among all counts from 3 to 120. For the rotation
angle metric on $\SO(3)$, the icosahedral group uniquely minimises the
covering radius for 60 rotations and the covering density among all
counts from 2 to 60, up to isometry.
\end{abstract}
\maketitle

\section{The simplex bound}\label{sec:intro}

On the unit sphere $S^3\subset\R^4$ write $d(p,q)=\arccos(p\cdot q)$.
For $0\le r\le\pi$ the closed cap $B(p,r)$ consists of the points at distance at most $r$
from $p$. Its volume and the density of a covering by $N$ such caps are
\[
 C(r)=4\pi\int_0^r\sin^2 v\,\dd v=\pi(2r-\sin 2r),
 \qquad \Delta(N,r)=\frac{N C(r)}{2\pi^2}.
\]
Density counts overlaps with multiplicity. Our comparison figure for
$0<r<\pi/2$ is the regular spherical tetrahedron $T_r$ with vertices
\[
 p_i=\cos r\, n+\sin r\,u_i,\qquad
 u_i\in S^3\cap n^\perp,\qquad u_i\cdot u_j=-1/3\quad(i\ne j),
\]
where $n$ is a unit vector. Its edge length $L_*$ satisfies
$1-\cos L_*=\frac43\sin^2 r$. The mean of the four vertices is
$\cos r\,n$, so no smaller cap contains them.

A spherical tetrahedron $T$ is the intersection of $S^3$ with the
nonnegative cone on four linearly independent unit vectors. Write
$V(T)$ for its volume and $\Omega(T)$ for the sum of its four solid
angles. Each angle is the area of the vertex link on the unit tangent
two-sphere, measured in steradians. Use $V_*,\Omega_*$ for these
quantities on $T_r$. Define
\[
 D_3(r)=\frac{C(r)\Omega_*}{4\pi V_*},
 \qquad \Bnd(r)=\frac{\pi\Omega_*}{2V_*}.
\]
We show below that $D_3(r)$ is the density inside $T_r$ of the four
radius-$r$ caps centred at its vertices.

\begin{theorem}[Covering bound]\label{thm:cover}
If $N$ closed caps of radius $0<r<\pi/2$ cover $S^3$, then
\[
 \Delta(N,r)\ge D_3(r),\qquad\text{equivalently}\qquad N\ge\Bnd(r).
\]
Equality holds precisely when the centres are distinct and form the
vertex set of a face-to-face tiling of $S^3$ by copies of $T_r$.
\end{theorem}

In the local theorem the least enclosing cap may be supported by two or three vertices.

\begin{theorem}[Tetrahedral comparison]\label{thm:local}
If a spherical tetrahedron $T$ is contained in a cap of radius
$0<r<\pi/2$, then
\[
             \frac{\Omega(T)}{V(T)}\ge\frac{\Omega_*}{V_*}.
\]
Equality holds if and only if $T$ is isometric to $T_r$.
\end{theorem}

The covering radius of a finite nonempty set $X\subset S^3$ is
$\max_{p\in S^3}\min_{x\in X}d(p,x)$. The equality configuration in
Theorem~\ref{thm:cover} with the most vertices has covering radius
\[
 r_{600}=\arcsin\sqrt{\frac{9-3\sqrt5}{16}}=0.3881395153\ldots .
\]

\begin{corollary}\label{cor:main}
The least covering radius of 120 points on $S^3$ is $r_{600}$.
The vertices of the regular 600-cell are the unique minimiser up to
orthogonal transformations. The corresponding density
\[
       \frac{60}{\pi}(2r_{600}-\sin 2r_{600})=1.4448040187\ldots
\]
is the minimum among all coverings by $4\le N\le120$ congruent
caps. Only isometric copies of this covering attain it.
\end{corollary}

\subsection*{Earlier work}
L.~\FT\ \cite{FT59,FT60} proposed the covering simplex bound in spaces
of constant curvature. The covering bound on $S^2$ is classical
\cite{FT64,LS}. Coxeter, Few and Rogers \cite{CFR} proved the
Euclidean covering theorem. K.~\Bor\ \cite{Bor78} proved the simplex
upper bound for packing density in Dirichlet cells in spaces of
constant curvature. G.~\FT's 2022 survey \cite[Section 2.2]{survey}
records the spherical and hyperbolic covering conjecture in higher
dimensions as open.

Dalla, Larman, Mani-Levitska and Zong \cite[Remark~2]{DLMZ} proposed
an approach through angle sums. They conjectured that among spherical
simplices inscribed in a cap the regular simplex minimises the sum of
the vertex angles divided by the volume. Theorem~\ref{thm:local}
proves this on $S^3$ for caps of radius less than $\pi/2$ and also
allows vertices inside the cap. A companion paper \cite{caps} proves
it in every dimension for $\sin^2r\le5/12$. Ivanov
\cite[Theorem~1.3 and Section~2]{Iva} used the same ratio, and the
same summation over a triangulation of the boundary of the convex hull
of the centres as in Section~\ref{sec:reduction}, with a different
local inequality, sharp only for mutually orthogonal vertices, to
solve Zong's problem on half-spaces containing the unit ball.

L.~\FT\ also conjectured that the 120 circumballs of the dodecahedral
cells of the regular 120-cell $\{5,3,3\}$ give the thinnest covering of
$S^3$ by congruent balls. Their centres are the vertices of the dual
600-cell. The survey \cite[Section 2.2]{survey} attributes the version
with at least four balls to his 1959 paper \cite{FT59}. In \emph{Regular Figures}
\cite{FT64}, L.~\FT\ poses the conjecture with at least
three balls. Corollary~\ref{cor:main} and the remark on $N=3$ in
Section~\ref{sec:density} settle both versions for at most 120 caps.
The comparison with $N>120$ remains open here. The optimal radii for
$N=5$ and $N=8$ were already known
\cite[Sections 6.5 and 6.7]{book}.

Jones and McPartlon \cite[preprint, pp.~4--5]{JM} state the spherical
simplex bound as Conjecture~2 and refer to Conjecture~6.7.3 of
K.~\Bor\ Jr.\ \cite{book}. They report that the sharp bound on
$S^{n-1}$ has been confirmed for $r\le1/\sqrt n$, citing a remark
of Coxeter, Few and Rogers \cite{CFR} and Lemma~6.8.4 of \cite{book}.
This range includes $r_{600}<1/2$ for $n=4$.

For the linear bound in the small-cap regime, Jones and McPartlon
\cite[preprint, Section 6]{JM} cite \Bor\ Jr.\ and Wintsche
\cite[Example 6.3]{BW}. That example uses radial projection and the
Euclidean simplex bound. On $S^d$ it gives a density lower bound $c d$
with an absolute constant $c>0$ for $r\le\arcsin(1/\sqrt{d+1})$.
For $d=n-1$ this includes $r\le1/\sqrt n$. The estimate does
not yield the 120-cap result. Even the full
Euclidean simplex constant would force only 119 caps at $r_{600}$,
as we show in Section~\ref{sec:density}. We use the radial projection
of \cite{BW} but compare the spherical tetrahedra directly.
Our contribution is the comparison for the full interval of radii
and the rigidity of equality, including uniqueness for 120 centres.
We make no priority claim for the small-cap bound or the optimal
120-point radius alone.

Larsen and Schmidt \cite[Section 2.5 and Table 4]{LS} used the regular
tetrahedron formula as a conjectural benchmark for sampling orientations.
Boyvalenkov et al.\ \cite[Theorem 5.1]{pol} solved a different extremal
problem for 120 points, the min-max polarisation problem. For covering
one maximises $\min_{p\in S^3}\max_{x\in X}p\cdot x$ over $X$.

\subsection*{Plan of the proof}
Section~\ref{sec:reduction} sums the local inequality over a triangulation.
Sections~\ref{sec:variation}--\ref{sec:disphenoid} prove it by varying
the six dihedral angles. We differentiate the cap constraint
even when the supporting set changes. With all four weights positive,
the stationarity equations first force opposite edges to agree.
Two second variations then exclude unequal lengths.
Section~\ref{sec:small} gives a separate integral proof when
$\sin^2r\le3/20$. Together with Sections~\ref{sec:reduction}
and~\ref{sec:equality} it suffices for the 120-point radius and
uniqueness. Section~\ref{sec:rotations} treats rotations.
Section~\ref{sec:density} proves strict monotonicity of $D_3$ and
completes the comparison across counts.

\subsection*{Formalisation}
Corollary~\ref{cor:main}, its extension to three caps in
Section~\ref{sec:density}, the case of 60 rotations in
Corollary~\ref{cor:so} and Corollary~\ref{cor:rotdensity} have been
formalised in Lean~4 with Mathlib. The formal statements give the
distance on $\SO(3)$ as $\arccos((\operatorname{tr}(A^{\mathsf T}B)-1)/2)$,
the rotation angle of $A^{-1}B$, and the densities as
$N(2r-\sin 2r)/(2\pi)$ and $M(\alpha-\sin\alpha)/\pi$, which are
$\Delta(N,r)$ and $\Delta_{\rm rot}(M,\alpha)$. Their identification
with spherical volume and Haar measure is not formalised, and neither
are Theorems~\ref{thm:cover} and~\ref{thm:local} for general radii,
Corollary~\ref{cor:count}, Proposition~\ref{prop:density} and the case
of four rotations. The formal proof takes a different route. It uses a
generic polar polytope with exponential weights in place of the
triangulation and the variational argument, and it compares directly
with the 600-cell, using exact polynomial certificates, in place of
Proposition~\ref{prop:density}. The source files are at
\url{https://github.com/wrenaquila7-sys/three-sphere-covering-lean}.

\section{From tetrahedra to coverings}\label{sec:reduction}

\subsection{The regular simplex density}
Let $P$ have columns $p_i$ and let $\lambda$ range over the coordinate
simplex $\lambda_i\ge0$, $\sum_i\lambda_i=1$. The points of $T$ are
$x=P\lambda/|P\lambda|$. If $n\cdot p_i\ge\cos r$ for all $i$, then
\[
       n\cdot x\ge\cos r,\qquad
       \sum_i\lambda_i\,x\cdot p_i=|P\lambda|\ge\cos r .
\]
Thus the whole tetrahedron is in the enclosing cap, and the caps of
radius $r$ at its vertices cover it.

For $T_r$ the entire sector of radius $r$ at each vertex lies in $T_r$.
To see this, put $a=\cos L_*=1-\frac43\sin^2r$.
The dot product of a vertex with a point of the opposite face is
$a/|w|$, where $w$ is a convex combination of the other three vertices.
For $a\le0$ this is less than $\cos r$. For $a>0$ we have
$|w|^2\ge(1+2a)/3$ by the sum of squares of the three coefficients, and
\[
 \frac{3a^2}{1+2a}<\frac{1+3a}{4}=\cos^2r,\qquad
 (1+3a)(1+2a)-12a^2=(1-a)(1+6a)>0 .
\]
A geodesic starting in a link direction remains in the three incident
face hemispheres up to length $\pi$. It cannot leave through the opposite
face by length $r$. Polar integration now gives the sum of the four
intersection volumes as $C(r)\Omega_* /(4\pi)$. This establishes the
claimed interpretation of $D_3$. We will need no sector formula on
irregular tetrahedra.

\begin{proof}[Proof of Theorem~\ref{thm:cover} from Theorem~\ref{thm:local}]
Discard repetitions and let $X$ be the remaining $M$ centres.
For every unit $v$ the support function of $Q=\operatorname{conv}X$
satisfies
\[
             h_Q(v)=\max_{p\in X}v\cdot p\ge\cos r .
\]
By separation $Q$ contains the closed Euclidean ball of radius $\cos r$
about zero. In particular it is four-dimensional, $M\ge5$, and zero
is interior. Each $p\in X$ is exposed by $p\cdot x$, since $p\cdot q<1$
for $q\ne p$ in $X$.

Triangulate the boundary by pulling the vertices in a fixed total order.
On each nonsimplex face, cone from its first vertex to the recursively
triangulated facets of that face which miss the vertex. Every ray in
the face from that vertex ends in such a facet, and the induced
triangulations agree on intersections by induction on dimension.
This deals with nonsimplicial facets and polygonal ridges without
introducing any new vertex. In a facet plane $n\cdot x=d$ with outward
unit normal $n$, we have $d\ge\cos r>0$. Each affine tetrahedron in it
has linearly independent vertices, since taking the dot product with
$n$ makes any linear dependence an affine one.

Every ray from zero meets $\partial Q$ once. Radial projection therefore
gives a face-to-face spherical triangulation, each tetrahedron lying
in a cap $B(n,r)$. The links at a centre partition its unit tangent
two-sphere up to boundaries. Summing gives
\[
 4\pi N\ge 4\pi M=\sum_T\Omega(T)
 \ge\frac{\Omega_*}{V_*}\sum_T V(T)
 =2\pi^2\frac{\Omega_*}{V_*}.
\]
Equality requires $M=N$ and every tetrahedron to be a copy of $T_r$.
In particular, two pieces of the same flat facet cannot share a triangle
in an equality configuration. Their fourth vertices would have the
same projection on the span of that triangle and opposite nonzero
normal components. The supporting plane would then have its normal
in the span of the triangle, whereas the equidistant supporting normal
of a regular tetrahedron is parallel to its four-vertex sum.
Conversely, in any tiling by copies of $T_r$ the vertex caps cover,
and summing their links gives equality.
\end{proof}

The restriction $r<\pi/2$ is essential. At $r=\pi/2$ the support condition
allows the origin on the boundary and even a segment as the hull.
Two antipodal closed hemispheres cover $S^3$. At $r=0$ no finite
covering exists.

\section{The variational problem}\label{sec:variation}

Fix $r$ and write
\[
 s=\sin^2r,\qquad g=1-s,\qquad x_* = 1-\cos L_* = 4s/3 .
\]
For Theorem~\ref{thm:local} we maximise the difference
\[
 F=2V-\tfrac K2\Omega,\qquad K=\frac{4V_*}{\Omega_*},
\]
over full-dimensional tetrahedra in a cap of radius $r$. The constant
$K$ stays fixed in every variation. We have $F(T_r)=0$.

\subsection{Degenerating tetrahedra}
Write $G=P^\top P$ and $J=|\det P|$. For uniform $\lambda$ in the
coordinate simplex,
\[
 V=\frac J6\,\E |P\lambda|^{-4}\le\frac{J}{6g^2}.
\]
Indeed, the part of the cone in the unit ball has four-volume $V/4$.
In coordinates $tP\lambda$ the Jacobian is $Jt^3$ with respect to
$\dd t\,\dd\lambda_1\,\dd\lambda_2\,\dd\lambda_3$. Integrate up to
$t=1/|P\lambda|$ and use $|P\lambda|\ge\sqrt g$.
Rotate all competitors into one fixed closed cap. A sequence approaching
a positive supremum of $F$ stays away from $J=0$, since $F\le2V$.
Compactness of the fourfold product of the cap and continuity at
independent tuples then give a maximum with $J>0$. This covers collisions
and all other losses of rank, without assigning solid angles to singular
tuples. It suffices to show that every full-dimensional maximum with
$F\ge0$ is a copy of $T_r$. This will exclude positive values, and
then any equality case will itself be a maximum.

\subsection{The angle differential}
Let $\ell_{ij}$ and $\theta_{ij}$ be the length and the interior
dihedral angle \emph{at the edge} $ij$. The four links are spherical
triangles. Spherical excess and the Schl\"afli formula give
\begin{equation}\label{eq:schlafli}
\begin{aligned}
 \Omega&=2\sum_{i<j}\theta_{ij}-4\pi, &
 2\,\dd V&=\sum_{i<j}\ell_{ij}\,\dd\theta_{ij},\\
 \dd F&=\sum_{i<j}(\ell_{ij}-K)\,\dd\theta_{ij}.
\end{aligned}
\end{equation}
For completeness, let $n_i$ be the inward unit normal to the face
$S_i$ opposite $p_i$. Differentiating $n_i\cdot p=0$ on that face
gives the outward velocity $\dot n_i\cdot p$. Its integral over the
faces gives $\dot V$ by first variation. On each great two-sphere
the position vector satisfies $\Delta p=-2p$. Integrating and applying
the divergence theorem on $S_i$ expresses $2\int_{S_i}p\,\dd A$ as
the sum of the edge lengths times their inward unit conormals.
At $S_i\cap S_j$ the conormal in $S_i$ is
$(n_j+\cos\theta\,n_i)/\sin\theta$. Pairing the two faces uses
\[
  \dot n_i\cdot n_j+n_i\cdot\dot n_j
       =\frac{\dd}{\dd t}(-\cos\theta)=\sin\theta\,\dot\theta .
\]
This gives the second identity in \eqref{eq:schlafli}, with the stated
sign and normalisation.

Along the regular family with edge length $L$ and angle $\theta$,
inversion of the Gram matrix $(1-a)I+a\one\one^\top$, $a=\cos L$,
gives
\[
 \cos\theta=\frac{a}{1+2a}.
\]
Indeed the inward normals are the normalised columns of $P^{-\top}$,
so their mutual dot products are the off-diagonal entries of the
inverse Gram matrix divided by its common diagonal entry.
As $L$ increases from zero to $\arccos(-1/3)$, $\theta$ increases
from $\theta_0=\arccos(1/3)$ to $\pi$. Since $V\to0$ at the small
end and $\theta_0>\pi/3$, \eqref{eq:schlafli} yields
\[
 0<K=\frac{\int_{\theta_0}^{\theta_*}L(\theta)\,\dd\theta}
              {\theta_*-\pi/3}<L_*<\pi .
\]

\subsection{Two functions of one edge}
For $0<x<2$ put
\[
 \ell(x)=\arccos(1-x),\qquad
 f(x)=\frac{\ell(x)-K}{\sin\ell(x)},\qquad h(x)=xf(x).
\]
We will use that $f$ is strictly increasing, $h$ is strictly convex, and
\begin{equation}\label{eq:derivatives}
 f'(x)=\frac{1-(1-x)f(x)}{x(2-x)},\qquad h'(x)=\frac{1+f(x)}{2-x}.
\end{equation}
The identities follow by differentiation. For the inequalities,
interpolate linearly in $K$ between $0$ and $\pi$. At these endpoints
$f$ is respectively
\[
 \int_0^\infty\frac{\dd t}{(1+t)^2-2xt},\qquad
 -\int_0^\infty\frac{\dd t}{(1-t)^2+2xt},
\]
as is seen by completing the square. Both integrands increase strictly
with $x$ for $t>0$. After multiplication by $x$ their second derivatives
are $4t(1\pm t)^2$ divided by the respective cubed denominators.
These are positive for almost every $t>0$.

\section{The enclosing cap in Gram coordinates}\label{sec:gram}

\subsection{The feasible set}
Work on the open set of positive definite $4$ by $4$ matrices $G$ with
diagonal entries one, in the six real coordinates $G_{ij}$, $i<j$.
Every such $G$ gives four unit vectors uniquely up to an orthogonal
map. Define
\[
 m(G)=\min_{\lambda_i\ge0,\ \sum_i\lambda_i=1}\lambda^\top G\lambda,
 \qquad b=\operatorname*{argmin}_{\lambda_i\ge0,\ \sum_i\lambda_i=1}
               \lambda^\top G\lambda,\qquad u=Gb .
\]
Positive definiteness gives uniqueness of $b$. Testing the directions
$e_i-b$ gives $u_i\ge m$, with equality for every $i$ such that $b_i>0$
since $b^\top u=m$. The axis $Pb/\sqrt m$ therefore has dot product at
least $\sqrt m$ with every vertex. On the other hand, for any unit $v$,
\[
         \min_i v\cdot p_i\le v\cdot Pb\le\sqrt m .
\]
Thus the smallest enclosing radius is $\arccos\sqrt m$, and the single
constraint on the six variables is $m(G)\ge g$.

The minimiser is continuous in $G$ by compactness and uniqueness.
Writing $\widetilde b$ for the minimiser at $G+E$, we have
\[
 \widetilde b^\top E\widetilde b\le m(G+E)-m(G)\le b^\top E b .
\]
The two bounds differ by $o(\|E\|)$. Hence $m$ is continuously
differentiable with $\dd m=b^\top(\dd G)b$, even when the set of
positive entries of $b$ changes. A contact with zero weight needs
no additional constraint.

\subsection{Independent angles}
Define
\[
 D=\operatorname{diag}\bigl(\sqrt{(G^{-1})_{ii}}\bigr),
 \qquad H=D^{-1}G^{-1}D^{-1}.
\]
The Gram matrix $H$ of the inward unit normals satisfies
$H_{kl}=-\cos\theta_{ij}$ for \emph{complementary} pairs
$\{i,j\}\cup\{k,l\}=\{1,2,3,4\}$. Since $H^{-1}=DGD$, normalising
the inverse twice returns $G$. This smooth involution, followed by
the complementary permutation of the six entries and inversion of
$-\cos$ on $(0,\pi)$, makes the angles smooth independent coordinates.
Taking the $kl$ principal minor of $G^{-1}$ gives
$D_{kk}^2D_{ll}^2\sin^2\theta_{ij}=(1-G_{ij}^2)/\det G$ by the
complementary minor identity. Thus
\begin{equation}\label{eq:minor}
         D_{kk}D_{ll}\sin\theta_{ij}=\frac{\sin\ell_{ij}}J .
\end{equation}

\subsection{The multiplier}
At a free stationary point \eqref{eq:schlafli} forces all six lengths
to equal $K$. This regular tetrahedron has $F<0$. Indeed, along the
regular family $\dd F/\dd\theta=6(L-K)$ is positive for $K<L\le L_*$
and $F(T_r)=0$.

Thus $m=g<1$ at every nonnegative maximum. A single positive
weight would give $m=1$. For any two positive weights
$\partial m/\partial G_{ij}=2b_i b_j>0$. The constraint is regular,
so the Karush--Kuhn--Tucker condition for maximising $F$ subject to
$m-g\ge0$ gives $\dd F=-\mu\,\dd m$ with $\mu\ge0$.
Indeed $\dd F$ vanishes on the tangent space of the level set, and
it is nonpositive in any direction strictly increasing $m$.
The multiplier is strictly positive because the free case was excluded.

\subsection{Differentiating the minimum}
Put $x_{ij}=1-G_{ij}$, including $x_{ii}=0$. For complementary $ij,kl$
define, on $m=g$,
\[
 W_{ij}=s-\sum_n b_n x_{nk}x_{nl}+\frac{(u_k-g)(u_l-g)}{g}.
\]
The differential of $m$ at a point of this level set and the
stationarity equations at a nonnegative maximum are respectively
\begin{equation}\label{eq:stationary}
\begin{aligned}
 \dd m&=-\frac{2g}{J}\sum_{i<j}\sin\ell_{ij}\,W_{ij}\,\dd\theta_{ij},\\
 f(x_{ij})&=t W_{ij},\qquad t=\frac{2g\mu}{J}>0 .
\end{aligned}
\end{equation}
To prove the first line put $M=GD(\dd H)DG$ and
$E=\operatorname{diag}(M_{ii})$. Since $\dd(H^{-1})=-DMD$ and the
diagonal of $H^{-1}$ is $D^2$, differentiation of the normalisation
of $H^{-1}$ gives
\[
 \dd G=-M+\tfrac12(EG+GE),\qquad
 \dd m=-b^\top M b+g\sum_n b_n M_{nn}.
\]
Here $b_nu_n=gb_n$ even at an index of zero weight. The coefficient
of $\dd H_{kl}=\dd H_{lk}$, viewed as one variable, is
\[
 -2D_{kk}D_{ll}\left(u_k u_l-g\sum_n b_nG_{nk}G_{nl}\right)
   =-2D_{kk}D_{ll}\,g W_{ij}.
\]
For the equality use
$\sum_n b_nG_{nk}G_{nl}=u_k+u_l-1+\sum_n b_n x_{nk}x_{nl}$.
Now $\dd H_{kl}=\sin\theta_{ij}\,\dd\theta_{ij}$ and
\eqref{eq:minor} give the differential, and the multiplier condition
with \eqref{eq:schlafli} gives the second line of \eqref{eq:stationary}.

On any path in $m=g$ we can therefore write, for \emph{any fixed} $t$,
\begin{equation}\label{eq:residual}
 \frac{\dd F}{\dd v}
  =\sum_{i<j}\sin\ell_{ij}\bigl(f(x_{ij})-t W_{ij}\bigr)
                         \frac{\dd\theta_{ij}}{\dd v}.
\end{equation}
This follows by subtracting a multiple of $\dd m/\dd v=0$. The identity
holds along the entire path even if the brackets vanish only at one
point.

\section{Two or three positive weights}\label{sec:support}

\subsection{A supporting diameter}
If only $b_1,b_2$ are positive, the closest point of the chord to the
origin is its midpoint. Thus $b_1=b_2=1/2$ and
\[
       p_{1,2}=\sqrt g\,n\pm\sqrt s\,e
\]
for orthonormal $n,e$. We have $x_{12}=2s>x_{34}$. Indeed the midpoint
of $p_3,p_4$ has squared norm $1-x_{34}/2$ and axial projection at
least $\sqrt g$. Equality in the diameter bound would make the two
midpoints coincide, contrary to independence.

For $i=3,4$ write $c_i=n\cdot p_i$, $v_i=e\cdot p_i$. Then
$u_i=\sqrt g\,c_i$ and
$\sum_n b_nG_{n3}G_{n4}=g c_3c_4+s v_3v_4$.
Substituting in $gW_{12}=u_3u_4-g\sum_n b_nG_{n3}G_{n4}$ gives
\[
 W_{12}=s(c_3c_4-v_3v_4)\le s=W_{34},
\]
by Cauchy--Schwarz and the definition of $W_{34}$. This contradicts
\eqref{eq:stationary} and strict increase of $f$.

\subsection{A supporting triangle}
Suppose $b_1,b_2,b_3$ are positive and $b_4=0$. For the three triples
$(i,j,k)=(1,2,3),(2,3,1),(3,1,2)$ put
\[
    x_i=x_{jk},\qquad y_i=x_{i4},\qquad A_i=(x_j+x_k-x_i)/2 .
\]
Solving $\sum_n b_n x_{ni}=s$ for $i=1,2,3$ gives
\[
       b_i=\frac{s A_i}{x_jx_k},\qquad A_i>0,\qquad x_i=A_j+A_k .
\]
Indeed the coefficient determinant is $2x_1x_2x_3$, and the displayed
solution satisfies $b_jx_k+b_kx_j=s$.
Every complementary pair has a supported index. The last term of
$W$ vanishes, while the product sum is $b_i x_jx_k=sA_i$ for $i4$
and $b_jx_k y_j+b_kx_j y_k=s(A_j y_j+A_k y_k)/x_i$ for $jk$.
With $\tau=ts>0$, \eqref{eq:stationary} becomes
\begin{equation}\label{eq:three}
 \begin{aligned}
  f(y_i)&=\tau(1-A_i),\\
  x_i f(x_i)&=\tau\bigl[A_j(1-y_j)+A_k(1-y_k)\bigr].
 \end{aligned}
\end{equation}
Order $x_1\ge x_2\ge x_3$. Then $A_1\le A_2\le A_3$, whence
$y_1\ge y_2\ge y_3$ by the first equation.

We will use the triangle with vertices $2,3,4$ and base $23$. Write
\[
 x=x_1,\quad y=y_2,\quad z=y_3,\qquad
 L=\ell(x),\quad Y=\ell(y),\quad Z=\ell(z).
\]
First $L>L_*>K$, since
\[
 s=\sum_{i,j\le3}b_i b_j x_{ij}\le x\Big(1-\sum_{i\le3}b_i^2\Big)
 \le 2x/3 .
\]
Next $z\le y<x$ and $z\le s$. In fact $\sum_{i\le3}b_i y_i\le s$
by $u_4\ge g$. Write $(a,d,c)=(A_1,A_2,A_3)$ and
$D_0=ad+dc+ca$. Summing the weights gives $s=x_1x_2x_3/(2D_0)$.
Since $2D_0-(a+d)(a+2c)=a(d-a)$, we have
\[
 x(1-b_3)-s=x-s(1+c/x_2)=\frac{x a(d-a)}{2D_0}\ge0 .
\]
But $(1-b_3)y\le s-b_3 z<s$, proving the strict comparison.

Let $\phi,\psi$ be the base angles at $2,3$ respectively.
Both are acute. In the cosine-law numerator at $3$ we have
\[
 (G_{24}-G_{23}G_{34})-(G_{14}-G_{13}G_{34})
       =y_1-y+(x-x_2)(1-z)\ge0 ,
\]
since $z\le s<1$. The $b$-weighted mean of $G_{i4}-G_{i3}G_{34}$
over $i=1,2,3$ is $u_4-gG_{34}\ge gz>0$, and the third term is
zero. Thus $G_{24}-G_{23}G_{34}>0$. The numerator at $2$ exceeds
this by $(1+G_{23})(G_{34}-G_{24})\ge0$.

We now derive an identity that these angles cannot satisfy. Multiply
the second equation in \eqref{eq:three} for $i=1$ by $2-x$. Then
\[
 x(2-x)f(x)=(G_{34}-G_{23}G_{24})f(y)
                     +(G_{24}-G_{23}G_{34})f(z).
\]
Indeed after substitution for $f(y),f(z)$ the coefficient of $G_{24}$
on the right, divided by $\tau$, is
$(1-c)-(1-x)(1-d)=(2-x)d$ because $x=d+c$. The coefficient of
$G_{34}$ is $(1-d)-(1-x)(1-c)=(2-x)c$. Now divide by $\sin L$
and apply the spherical cosine law to obtain
\begin{equation}\label{eq:base}
            L-K=(Y-K)\cos\phi+(Z-K)\cos\psi .
\end{equation}

Along the unit speed geodesic $w(v)$ from $p_2$ to $p_3$ let
$\rho(v)=d(w(v),p_4)$. Since $p_4$ has a component outside
$\operatorname{span}(p_2,p_3)$, we have $0<\rho<\pi$ and
$\cos^2\rho+\sin^2\rho\,(\rho')^2<1$ by projection onto $w,w'$.
Twice differentiating $\cos\rho=w\cdot p_4$ gives
\[
 (\rho^2/2)''=(\rho')^2+\rho\cot\rho\,\big(1-(\rho')^2\big)<1 .
\]
Here $\sin\rho-\rho\cos\rho>0$ by differentiation. The endpoint
derivatives of $\rho^2/2$ are $-Y\cos\phi$ and $Z\cos\psi$.
Integration gives $Y\cos\phi+Z\cos\psi<L$. If
$\cos\phi+\cos\psi\ge1$, subtracting $K(\cos\phi+\cos\psi)$ contradicts
\eqref{eq:base}. If the sum is less than one, positivity of both cosines
and $Y,Z\le L$ bound the right side of \eqref{eq:base} by
$(L-K)(\cos\phi+\cos\psi)<L-K$. This excludes the last case with a
zero weight.

\section{Four positive weights and opposite edges}\label{sec:opposite}

Now $Gb=g\one$. For complementary pairs $ij,kl$ put
\[
 d_{ij}=x_{ij}/s,\qquad M_{ij}=\sum_n b_n d_{nk}d_{nl}.
\]
Since $W_{ij}=s-s^2M_{ij}$, the differences $d_{ij}-d_{kl}$ and
$M_{ij}-M_{kl}$ have strictly opposite signs or are both zero, by
\eqref{eq:stationary}. We will show this forces all opposite edges
to agree.

Give edge $ij$ the weight $b_i b_jd_{ij}$. Label the six positive
weights in opposite pairs as follows.
\[
\begin{array}{c|ccc|ccc}
 ij &12&13&14&34&24&23\\ \hline
 b_i b_j d_{ij}&A&B&C&A'&B'&C'
\end{array}
\]
Since $\sum_j b_j d_{ij}=1$, the incident sums are
\[
 \begin{array}{ll}
 b_1=A+B+C, & b_2=A+B'+C',\\
 b_3=A'+B+C', & b_4=A'+B'+C .
 \end{array}
\]
Put $P_0=\prod_i b_i$, $N_A=P_0(M_{12}-M_{34})$ and
$D_A=P_0(d_{12}-d_{34})$. We have
\begin{equation}\label{eq:weights}
 \begin{aligned}
 N_A&=b_2 BC+b_1 B'C'-b_4 BC'-b_3 B'C\\
    &=A(BC+B'C')-A'(BC'+B'C),\\
 D_A&=A b_3 b_4-A' b_1 b_2\\
    &=N_A+(A-A')(BB'+CC'-AA').
 \end{aligned}
\end{equation}
Here $M_{12}=b_1d_{13}d_{14}+b_2d_{23}d_{24}$ and
$M_{34}=b_3d_{13}d_{23}+b_4d_{14}d_{24}$. Multiplying by $P_0$
gives the first line. Upon substituting the incident sums the terms
free of $A,A'$ cancel by
\[
 (B'+C')BC+(B+C)B'C'=(B'+C)BC'+(B+C')B'C .
\]
For the last line put $S=B+B'+C+C'$ and expand
\[
 \begin{aligned}
 b_3b_4&=(A')^2+A'S+BB'+CC'+BC+B'C',\\
 b_1b_2&=A^2+AS+BB'+CC'+BC'+B'C .
 \end{aligned}
\]
The terms $AA'S$ cancel and $A(A')^2-A'A^2=-(A-A')AA'$.

Let $\alpha=(A-A')/(A+A')$, $\beta=(B-B')/(B+B')$,
$\gamma=(C-C')/(C+C')$ and $\Pi=(A+A')(B+B')(C+C')$.
Twice $N_A$ is
\[
 (A-A')(B+B')(C+C')+(A+A')(B-B')(C-C').
\]
The permutation $(2\,3\,4)$ fixes $1$ and sends $12,13,14$ to
$13,14,12$ and $34,24,23$ to $24,23,34$. Applying it once and twice
defines the $B$ and $C$ differences in the same order as in the table.
Thus all three identities are
\[
\begin{array}{ll}
 2N_A=\Pi(\alpha+\beta\gamma), &
 D_A=N_A+(A-A')(BB'+CC'-AA'),\\
 2N_B=\Pi(\beta+\gamma\alpha), &
 D_B=N_B+(B-B')(CC'+AA'-BB'),\\
 2N_C=\Pi(\gamma+\alpha\beta), &
 D_C=N_C+(C-C')(AA'+BB'-CC').
\end{array}
\]

If at least two normalised differences are nonzero, select the two
largest absolute values $a_1\ge a_2>0$, and call the third $a_3$.
All three are less than one. Thus $a_2a_3<a_1$ and $a_1a_3<a_2$.
For each selected pair the $N$ difference has the strict sign of the
corresponding weight difference. At most one of $AA',BB',CC'$ exceeds
the sum of the other two, so for at least one selected pair the $D$
difference retains that same strict sign. This contradicts the sign
requirement.

If only one is nonzero we may take it to be $\alpha$. Then $B=B'$ and
$C=C'$, so
\[
 N_A=2BC(A-A'),\qquad D_A=(A-A')\big((B+C)^2-AA'\big).
\]
Strict Ptolemy gives $\sqrt{AA'}<\sqrt{BB'}+\sqrt{CC'}=B+C$.
Indeed, for $c_{ij}=|p_i-p_j|$, the three square roots are
$\sqrt{P_0}/(2s)$ times $c_{12}c_{34},c_{13}c_{24},c_{14}c_{23}$
respectively. Invert the three vectors $p_j-p_1$ by $v\mapsto v/|v|^2$.
Their mutual distances become $c_{jk}/(c_{1j}c_{1k})$. The images
remain linearly independent, so their triangle inequalities are
strict. Clearing denominators proves the assertion. Again $N_A$ and
$D_A$ have the same strict sign, a contradiction.

It follows that $A=A'$, $B=B'$ and $C=C'$. All incident sums now
coincide, so $b_i=1/4$ for every $i$. Cancelling the common factors
in the edge weights gives equal opposite lengths.

\section{Two variations with equal opposite edges}\label{sec:disphenoid}

Write $x,y,z$ for $x_{ij}$ on the pairs $(12,34),(13,24),(14,23)$,
respectively. We have $x+y+z=4s$ by $Gb=g\one$.
In addition to the constant vector use the three sign vectors
\[
 v_x=(1,1,-1,-1)^\top,\quad v_y=(1,-1,1,-1)^\top,\quad
 v_z=(1,-1,-1,1)^\top .
\]
The four eigenvalues of $G$ in this orthogonal basis are
$4g,4s-2x,4s-2y,4s-2z$. In particular $0<x,y,z<2s$, and all small
changes preserving the sum are feasible. The eigenvalues stay positive
and $b=\one/4$ still minimises with $m=g$.

For an edge of type $x$, two terms of weight $1/4$ contribute $yz$
to the product sum in $W_{ij}$. Thus \eqref{eq:stationary} gives
\begin{equation}\label{eq:pairs}
 \begin{gathered}
 f(x)=t(s-yz/2),\quad f(y)=t(s-zx/2),\quad f(z)=t(s-xy/2),\\
 h(w)=tsw-txyz/2\qquad(w=x,y,z).
 \end{gathered}
\end{equation}
Strict convexity of $h$ excludes three distinct points of its graph
on this line. If there are two values, permute the pairs to write them
as $x,y,y$, $x\ne y$. The secant slope between $x$ and $y$ is $ts$.

\subsection{The angles on the three pairs}
For the moment allow all three variables to vary. Set
\[
 m_0=(4g)^{-1},\qquad m_w=(4s-2w)^{-1}\quad(w=x,y,z),\qquad
 S_m=m_0+m_x+m_y+m_z .
\]
Since all four eigenvectors have norm two,
\[
       4G^{-1}=m_0\one\one^\top+m_xv_xv_x^\top+
                      m_yv_yv_y^\top+m_zv_zv_z^\top .
\]
Every diagonal entry on the right is $S_m$. In positions $34$ and
$12$, the two signs agree in $v_x$ and disagree in $v_y,v_z$.
In positions $24,13$ they agree only in $v_y$, and in $23,14$ only
in $v_z$. Normalising and taking the entry complementary to each edge
gives the three angles
\begin{equation}\label{eq:angles}
 \begin{aligned}
 -\cos\theta_x&=(m_0+m_x-m_y-m_z)/S_m,\\
 -\cos\theta_y&=(m_0-m_x+m_y-m_z)/S_m,\\
 -\cos\theta_z&=(m_0-m_x-m_y+m_z)/S_m .
 \end{aligned}
\end{equation}

\subsection{Splitting a repeated longer pair}
Suppose $y>x$ and vary the three variables as $(x,y+v,y-v)$.
At $v=0$ the derivative of $S_m$ is zero, while the three numerator
derivatives in \eqref{eq:angles} are $0,4m_y^2,-4m_y^2$.
Thus the angle derivatives are zero, strictly positive and strictly
negative, respectively. In \eqref{eq:residual} fix $t$ at its value
at the stationary point. All brackets vanish at zero. Their derivatives
on the two split pairs are
\[
   \pm\bigl(f'(y)-tx/2\bigr)=\pm\frac{h'(y)-ts}{y},
\]
using $f(y)=t(s-xy/2)$. Since $h'(y)>ts$ by strict convexity,
each split pair contributes positively to $F''(0)$, and the unchanged
pair contributes zero. This excludes a maximum.

\subsection{Varying a single longer pair}
Now $x>y$. Use $x$ as the variable, with $y=2s-x/2$ twice repeated.
Write
\[
 U=s-y^2/2,\qquad W=s-xy/2,\qquad R=Wf(x)-Uf(y).
\]
Here $U>0$ since $y<4s/3$, and $W\ge s(1-s)>0$ since
$xy=2sx-x^2/2\le2s^2$. In \eqref{eq:angles}, $m_0+m_x$ increases
with positive derivative and $m_y+m_z=2/x$ decreases with negative
derivative, so $\theta_x'>0$.

Put $L=\ell(x)$, $Y=\ell(y)$, $p=\sin L$, $q=\sin Y$. Counting
the two edges of type $x$ and the four of type $y$, the first line of
\eqref{eq:stationary} along $m=g$ gives
$2pU\theta_x'+4qW\theta_y'=0$. Eliminate $\theta_y'$ in
$F'=2p f(x)\theta_x'+4q f(y)\theta_y'$ to get
\begin{equation}\label{eq:path}
                   F'=\frac{2p}{W}\,\theta_x' R .
\end{equation}
We will prove $R'>0$ at the stationary point $R=0$.

First differentiate along the path, using $y'=-1/2$, $U'=y/2$,
$W'=x/4-y/2$. This gives
\[
      R'=W'f(x)+W f'(x)-U'f(y)+\tfrac U2 f'(y).
\]
Only now substitute $f(x)=tU$, $f(y)=tW$ at the point and use
\eqref{eq:derivatives}. We obtain
\begin{equation}\label{eq:Rprime}
 \begin{aligned}
 R'&=W\bigl(f'(x)-ty/2\bigr)
      +\tfrac U2\bigl(f'(y)+t(x/2-y)\bigr)\\
   &=\frac W{p^2}(1-tP)+\frac U{2q^2}(1-tQ),\\
 P&=(1-x)U+yp^2/2,\qquad Q=(1-y)W+(y-x/2)q^2 .
 \end{aligned}
\end{equation}
We estimate the sum in \eqref{eq:Rprime} without requiring either
term separately to be positive.

Set $\delta=(L-Y)/2\in(0,\pi/2)$. Subtracting $Y-K=tqW$ from
$L-K=tpU$ gives
\[
 \frac1t=\frac{pU-qW}{L-Y}
     =\frac{\tan\delta}{\delta}\,B,\qquad
 B=\frac12\left[W(2-x-y)+\frac y2 p(p+q)\right] .
\]
Indeed $U-W=y(x-y)/2$, $(x-y)/(p+q)=\tan\delta$ and
$(p-q)(p+q)=(x-y)(2-x-y)$. Hence $1/t>B>0$.
Put $D_P=8(B-P)/(x-y)$ and $D_Q=8(B-Q)/(x-y)$. On replacing
$1/t$ by $B$ in \eqref{eq:Rprime} after factoring out $t$, we get
\[
 R'>\frac{tU(x-y)}{16q^2}
            \left(\frac{2Wq^2}{Up^2}D_P+D_Q\right).
\]
It remains to prove
\begin{equation}\label{eq:combined}
                     \frac{2Wq^2}{Up^2}D_P+D_Q\ge0 .
\end{equation}

We have $y<x<2y$ and $x+2y=4s<4$, since $x<2s$. Rationalising
with $(pq)^2-y^2(2-x)^2=2y(2-x)(x-y)$ yields
\[
 H_0=\frac{pq-y(2-x)}{x-y}
     =\frac{2}{1+\sqrt{x(2-y)/(y(2-x))}} .
\]
Substitute $4s=x+2y$, $p^2=x(2-x)$, $q^2=y(2-y)$ and
$pq=y(2-x)+(x-y)H_0$ into $8(B-P)$ and $8(B-Q)$. Dividing by
$x-y$ gives
\[
 D_P=4xy+x-6y+2yH_0,\qquad D_Q=10y-8y^2-x+2yH_0 .
\]

\emph{Case $x+y\le2$.}
Here $x\le4/3$ and $y\le1$. The radicand in $H_0$ is at most $6$
since $x/y<2$ and $2-x\ge2/3$. In particular $H_0\ge1/2$, and
\[
 \begin{aligned}
 D_Q&\ge11y-8y^2-x\ge3y-x>0,\\
 2D_P+D_Q&\ge8y(x-y)+x+y>0 .
 \end{aligned}
\]
Since $q^2\le p^2$ and $W\le U$, the left side of \eqref{eq:combined}
is a convex combination of these two positive quantities.

\emph{Case $x+y\ge2$.}
We have $x\ge1$ and $q\ge p$. Using $pq\ge p^2$ gives
$H_0\ge2-x$, so $D_P\ge x+2y(x-1)>0$.
For $y\le1$ we have $D_Q\ge10y-8y^2-x\ge2y-x>0$.
For $y>1$ use
\[
 pq=p^2+(x-y)(x+y-2)\frac{p}{p+q}
\]
to rewrite the other difference as
\[
 D_Q=14y-8y^2-(2y+1)x+2y(x+y-2)\frac{p}{p+q}.
\]
The first three terms sum to at least $-4(y-1)^2$ by $x\le4-2y$.
Also $p\ge2-x$, $p+q\le2$ and $(2-x)/2\ge y-1$.
Since $x+y-2\ge2(y-1)$, the last term is at least $4y(y-1)^2$.
Thus $D_Q\ge4(y-1)^3>0$, proving \eqref{eq:combined} in this case too.

We conclude that $R'>0$. By \eqref{eq:path} this gives a strict local
minimum on the path, again excluding a maximum. The only remaining
possibility is $x=y=z=4s/3$, which gives the regular Gram matrix.
By the compactness argument in Section~\ref{sec:variation}, this proves
Theorem~\ref{thm:local} including its equality assertion.\qed

\subsection{Why the second variations are needed}
The stationary equations admit both orderings. For example,
take $s=3/4$. The regular tetrahedron is an orthant of $S^3$ with
$V_*=\pi^2/8$ and $\Omega_*=2\pi$, so $K=\pi/4$. Consider $R$ on
the entire interval $0<x<3/2$ with $y=(3-x)/2$. We have $R(1)=0$
and
\[
 R'(1)=3/8-3\pi/16<0,\qquad
 \lim_{x\downarrow0}R(x)=-\infty .
\]
At the other endpoint the limit of $R/U$ is
$\pi/(3\sqrt3)-f(3/4)>0$. Indeed $\arcsin(1/4)>1/4$ gives
$f(3/4)<(\pi-1)/\sqrt{15}<\pi/(3\sqrt3)$, where the last
inequality follows from $\pi<7/2$ and $15/7<\sqrt5$.
Thus $R$ has a zero on each side of $1$. At either zero $W>0$ and
$y>3/4$ imply $t=f(y)/W>0$, so that all of \eqref{eq:pairs} holds.
In each case the eigenvalues are positive and $m=g$. The differential
in \eqref{eq:stationary} then gives $\dd F=-\mu\,\dd m$ with
$\mu=tJ/(2g)>0$. First-order stationarity alone cannot force regularity.

\section{A second proof for small caps}\label{sec:small}

We give a proof of Theorem~\ref{thm:local} for $0<s=\sin^2r\le3/20$
that uses only integration on ordinary simplices. This suffices at
$r_{600}$, since $(9-3\sqrt5)/16<3/20$ by $\sqrt5>11/5$.
The determinant of the vertices cancels, so the argument is uniform
even for tetrahedra arbitrarily close to degeneracy.

\subsection{Two integrals}
Let $P$ have the unit vertices as columns, $J=|\det P|$ and
\[
 d_{ij}=(1-p_i\cdot p_j)/s,\qquad a=4/3,\qquad
 D(\lambda)=\sum_{i,j}d_{ij}\lambda_i\lambda_j .
\]
In this section $m$ denotes the mean of the six off-diagonal edge
values $d_{ij}$, $i<j$. In the regular case these are all $a$.
For nonnegative coordinates summing to one we have
\[
 1-s\le|P\lambda|^2=1-sD(\lambda)\le1 .
\]
In particular $0\le D\le1$. At $\lambda_i=1/4$ we get $3m/4\le1$,
so $m\le a$.

Use uniform probability on each coordinate simplex. Choose
$\lambda$ on the full simplex, and independently choose $i$ uniformly
in $\{1,2,3,4\}$ and $\beta$ uniformly on the face $\beta_i=0$.
Set
\[
 \begin{aligned}
 z&=\sum_j d_{ij}\beta_j,\qquad T_i=2z-D(\beta)-sz^2,\\
 A&=\E_{i,\beta}T_i^{-3/2},\qquad
 B=\E_\lambda(1-sD(\lambda))^{-2}.
 \end{aligned}
\]
The squared length of the projection of $P\beta$ on $p_i^\perp$ is
$1-sD(\beta)-(1-sz)^2=sT_i>0$ by independence. The tangent cone at
$p_i$ is generated by the projections of the other three vertices.
Their absolute three-dimensional determinant is $J$, as follows by
adjoining $p_i$ and adding back the components along it.
Integration in the unit ball over a cone on $k$ independent generators
with matrix $Q$ gives spherical measure
$|\det Q|\E |Q\lambda|^{-k}/(k-1)!$. Indeed the Jacobian in
$tQ\lambda$ is $|\det Q|t^{k-1}$, the upper limit is $1/|Q\lambda|$,
and the coordinate simplex has volume $1/(k-1)!$ in its first $k-1$
coordinates. Apply this for $k=4$ and $3$ to obtain
\begin{equation}\label{eq:integrals}
 V=\frac{JB}{6},\qquad
 \Omega_i=\frac J2\,\E_{\beta\mid i}(sT_i)^{-3/2},\qquad
 \frac{\Omega}{V}=\frac{12}{s^{3/2}}\frac AB .
\end{equation}

\subsection{A lower bound for the angle integral}
Write $b=\sum_j\beta_j^2$. The regular value of $T_i$ is
$T_*=a(1+b-sa)$, so $3/2\le T_*\le8/3$ by $1/3\le b\le1$ and
$s\le3/20$. Fix the three face coordinates and average over all
assignments of the distinguished index and the remaining three
labels. Denote this average by a bar. Then $\overline z=m$,
$\overline{D(\beta)}=m(1-b)$ and
\[
 T_*-\overline{T_i}
   =(a-m)(1+b-2sa)+s\,\overline{(z-a)^2}
   \ge s\,\overline{(z-a)^2}.
\]
Use the tangent line to $t^{-3/2}$ at $T_*$ before averaging.
With $E=\E_{i,\beta}(z-a)^2$ we get
$A-A_*\ge\frac32(8/3)^{-5/2}sE$. Since $A_*\le(3/2)^{-3/2}$,
\begin{equation}\label{eq:angleinc}
 \frac A{A_*}-1\ge\frac32(8/3)^{-5/2}(3/2)^{3/2}sE
                        =\frac{243}{1024}sE .
\end{equation}

\subsection{An upper bound for the volume integral}
Write $e_{ij}=d_{ij}-m$ off the diagonal, $e_{ii}=0$, and
$X=\sum_{i,j}e_{ij}\lambda_i\lambda_j$. Then
\[
 D(\lambda)=m\Big(1-\sum_j\lambda_j^2\Big)+X .
\]
The first term is the average over permutations of $\lambda$ and
is bounded above by its regular counterpart. On $[0,1]$ the increasing
function $(1-st)^{-2}$ has second derivative at most
$6s^2/(1-s)^4$. Expand at the permutation average. The linear
term averages to zero, so $B_*\ge1$ gives
\[
             \frac B{B_*}-1\le\frac{3s^2}{(1-s)^4}\E X^2 .
\]

Put $U=\sum_{i<j}e_{ij}^2$ and $W=\sum_i(\sum_j e_{ij})^2$. We claim
\begin{equation}\label{eq:moments}
       \E X^2=\frac{U+W}{210},\qquad
       E=(a-m)^2+\frac{2U+W}{48}.
\end{equation}
For uniform coordinates in $k$ parts the monomial moment is
$(k-1)!\prod_j n_j!/(k-1+\sum_j n_j)!$ by successive beta integrals.
In $X^2$ sum over ordered pairs of unordered edges, with the common
factor $4$ from $X=2\sum_{i<j}e_{ij}\lambda_i\lambda_j$.
Equal, incident distinct and disjoint edges have moment numerators
$4,2,1$ over $840$. Subtract one from every numerator using
$\sum_{i<j}e_{ij}=0$. Equal pairs now contribute $3U$, and the
incident distinct sum is $W-2U$. This proves the first identity.
On the face opposite $i$ the moments of $\beta_j^2$ and
$\beta_j\beta_k$ for distinct remaining indices are $1/6$ and
$1/12$. Thus
\[
 \E_{\beta\mid i}(z-m)^2=
 \frac1{12}\left(\sum_j e_{ij}^2+\Big(\sum_j e_{ij}\Big)^2\right).
\]
Average over $i$ and use $\E z=m$ to obtain the second identity.

Consequently $\E X^2\le(8/35)E$ and, for $E>0$,
\[
 \frac B{B_*}-1\le
 \frac{24}{35}\frac{s}{(1-s)^4}\,sE
 \le\frac{24}{35}\frac{3/20}{(17/20)^4}\,sE
 <\frac{243}{1024}sE\le\frac A{A_*}-1 .
\]
Thus \eqref{eq:integrals} gives strict inequality for $E>0$. If $E=0$,
\eqref{eq:moments} forces $m=a$ and $U=0$, so the Gram matrix is
the regular one. This proves equality only for $T_r$ up to isometry.\qed

\section{Equality and optimal radii}\label{sec:equality}

\subsection{Forced continuation}
Suppose $S^3$ is tiled face to face by copies of $T_r$.
The dihedral angle is $\theta_*=2\pi/k$ for an integer $k$, since
the angles at any edge sum to $2\pi$. Inverting the regular Gram
matrix gives $\cos\theta_*=a/(1+2a)$ with $a=1-4\sin^2r/3$,
as in Section~\ref{sec:variation}. Thus $\pi/3<\theta_0<\theta_*<\pi$,
so $k=3,4,5$. Each value determines at most one $r$.

For a given edge length, two such tilings are congruent. An isometry
matching one ordered tetrahedron to another exists by equality of their
Gram matrices. Across a triangle, the three dot products of the fourth
vertex with the shared vertices determine its orthogonal projection
onto their span. Unit length leaves two choices, one on each side.
Only the opposite choice can give the neighbour. The adjacency graph
through triangles is connected, since a path joining two cell interiors
can be perturbed to cross triangles transversally and miss the edges
and vertices. The matching therefore extends to every cell. In
particular any correspondence between ordered cells of one such tiling
extends to a symmetry.

\subsection{The three tilings}
Here are the regular polytopes whose radially projected facets realise
the three possibilities. The parameter $a$ is the dot product on
a facet edge.
\[
 \begin{array}{lccccc}
 \toprule
 \text{Polytope}& k & \text{Vertices}&\text{Facets}&a&r\\
 \midrule
 \text{5-cell}   &3&5&5&-1/4&\arccos(1/4)\\
 \text{16-cell}  &4&8&16&0&\pi/3\\
 \text{600-cell} &5&120&600&(1+\sqrt5)/4&r_{600}\\
 \bottomrule
 \end{array}
\]
For the first row take the five vertices of a regular $4$-simplex,
obtained by normalising $e_i-\one/5$ in $\one^\perp\subset\R^5$.
For the second take $\{\pm e_i:1\le i\le4\}\subset\R^4$, whose hull
has one facet for each choice of four signs. The formula for the radius
in every row is $\cos^2r=(1+3a)/4$, the squared norm of a facet mean.

For use with rotations we give a construction of the third row.
Identify $S^3$ with the unit quaternions. Conjugation on imaginary
quaternions gives the homomorphism $\rho:S^3\longrightarrow\SO(3)$.
For a unit imaginary $u$, conjugation by $\cos t+u\sin t$ fixes $u$
and acts on $u^\perp$ in the imaginary space by
$v\mapsto v\cos 2t+(u\times v)\sin 2t$, by quaternion multiplication.
Thus $\rho$ is onto with kernel $\{1,-1\}$.

Let $I$ be the rotation group of a regular icosahedron and
$\Gamma=\rho^{-1}(I)$. The identification of the binary icosahedral
group $\Gamma$ with the vertex set of the 600-cell is well known
\cite{CL,EKZ}. We give the details that determine all the facets. The axes of nonidentity rotations of
the icosahedron run through opposite vertices, face centres or edge
midpoints. Indeed, the intersection of the axis with the boundary
must be fixed, so the face, edge or vertex containing it in its relative
interior is preserved. The respective cyclic stabilisers have orders
$5,3,2$ by regularity and the incident polygons. This gives
$1+6\cdot4+10\cdot2+15=60$ rotations, hence $120$ lifts.
The least positive rotation angle is $2\pi/5$, so the largest real
part of an element of $\Gamma$ other than $1$ is
\[
             a=\cos(\pi/5)=(1+\sqrt5)/4 .
\]
It is attained at the twelve quaternions
$a+\sqrt{1-a^2}\,u$, where $u$ ranges over the unit icosahedral
vertices. Since $p\cdot q=\operatorname{Re}(\bar p q)$, left
multiplication transports this description of the nearest neighbours
to every vertex of $\Gamma$. These points span $\R^4$ and are
antipodally paired, so zero is interior to their hull.

Two of the twelve neighbours of $1$ have dot product $a$ exactly
when their directions have dot product
$(a-a^2)/(1-a^2)=1/\sqrt5$. These are the adjacent vertices of the
icosahedron. For instance, its coordinates before normalisation are
the cyclic permutations of $(0,\pm1,\pm\varphi)$ with
$\varphi=(1+\sqrt5)/2$. Distinct nonopposite vertices have dot product
$\pm\varphi/(1+\varphi^2)=\pm1/\sqrt5$ after normalisation.
The five neighbours of each vertex form a pentagon, so the mutually
adjacent triples are the twenty triangular faces.

Join two elements of $\Gamma$ when their dot product is $a$. Each
vertex belongs to twenty complete subgraphs on four vertices, one for
each such triangle in its neighbour graph. Thus there are
$120\cdot20/4=600$ of these quadruples. Each spans a facet.
Its Gram matrix is positive definite, and its vertex sum has dot
product $1+3a$ with each member, at most $4a<1+3a$ with every
outsider. Every triangular ridge in this list belongs to exactly two
listed facets, since the corresponding edge in the neighbour
icosahedron belongs to two faces. The list is therefore closed under
facet adjacency. Radial projection and the same path argument as above
show that it exhausts the boundary. We obtain a tiling by congruent
regular tetrahedra with five around each edge. Forced continuation
gives transitivity on ordered facets, so this is the regular 600-cell.

\subsection{The count bound and its inverse}
In any row, with $N$ vertices and $F_0$ facets, summing volumes and
links gives
\[
      V_*=\frac{2\pi^2}{F_0},\qquad
      \Omega_*=\frac{4\pi N}{F_0},\qquad \Bnd(r)=N .
\]
The four vertex caps cover each facet by Section~\ref{sec:reduction}.
Moreover the unit outward normal to the facet has dot product
$\cos r$ with those four centres and at most $\cos r$ with all others.
Thus the covering radius is attained.

If $N$ caps of smaller radius covered, apply the hull construction to
that covering and compare its tetrahedra at the displayed radius $r$
of the row. The total count forces equality, although every piece fits
in a smaller cap and $T_r$ does not. This is impossible. At $r$ itself
Theorem~\ref{thm:cover} and forced continuation give uniqueness.
This recovers the five-point theorem \cite[Theorem 6.5.1]{book}
and the eight-point theorem of Dalla, Larman, Mani-Levitska and
Zong \cite{DLMZ}, in each case with uniqueness of the extremal
configuration. For the 600-cell we obtain
\[
 L_*=\pi/5,\qquad \sin^2 r_{600}=\tfrac34(1-\cos(\pi/5))
   =\frac{9-3\sqrt5}{16},\qquad
 V_*=\frac{\pi^2}{300},\qquad \Omega_*=\frac{4\pi}{5}.
\]
This proves the fixed-count part of Corollary~\ref{cor:main}, since
$C(r)$ is strictly increasing. The proof of that part uses only
the local comparison at $r_{600}$, so Section~\ref{sec:small}
gives an independent route to it.

\begin{corollary}\label{cor:count}
For $N\ge5$ every $N$-point set on $S^3$ has covering radius at
least $\Bnd^{-1}(N)$, with equality only in the three rows above.
For $1\le N\le4$ the radius is at least $\pi/2$.
\end{corollary}

\begin{proof}
The last assertion follows from the interior ball condition.
The count function is continuous and strictly decreasing. Indeed
\eqref{eq:schlafli} and $K<L_*$ give
\[
 \frac{\dd}{\dd\theta_*}\frac{\Omega_*}{V_*}
   =\frac{12V_*-3L_*\Omega_*}{V_*^2}
   =\frac{3\Omega_*}{V_*^2}(K-L_*)<0,
\]
and $\theta_*$ increases with $r$. At zero the count tends to infinity because
$V_*\to0$ and $\Omega_*\to12\theta_0-4\pi>0$.
As $r\uparrow\pi/2$ we have $\theta_*\to\pi$ and $\Omega_*\to8\pi$.
Under the central projection $p\mapsto p/(n\cdot p)-n$ of the open
hemisphere to $n^\perp$, the images of $T_r$ are dilates by $\tan r$
of the convex hull of the $u_i$. They exhaust $n^\perp$
since zero is interior to this hull. Hence $V_*\to\pi^2$ and
$\Bnd(r)\to4$. The inverse exists on $(4,\infty)$ and the result
follows from Theorem~\ref{thm:cover}. For evaluation one can use
\eqref{eq:schlafli} in the form
\[
 \Bnd(r)=\frac{2\pi(\theta_*-\pi/3)}
 {\displaystyle\int_{\theta_0}^{\theta_*}
       \arccos\!\left(\frac{\cos t}{1-2\cos t}\right)\dd t}.
 \qedhere
\]
\end{proof}

\section{Covering the rotation group}\label{sec:rotations}

On $\SO(3)$ use the distance $d_{\rm rot}(A,B)$ equal to the rotation
angle of $A^{-1}B$ in $[0,\pi]$. This fixes the normalisation of the
metric. In terms of the quaternion map above,
\[
 d_{\rm rot}(\rho(p),\rho(q))
   =2\arccos|p\cdot q|
   =2\min\{d(p,q),d(p,-q)\}.
\]
Thus the maximum misorientation, or covering radius, of a set of $M$
rotations is twice the covering radius of its full antipodal lift of
$2M$ points \cite[eq.~(12)]{LS}. For $M\ge3$ this gives the lower
bound $2\Bnd^{-1}(2M)$.

\begin{corollary}\label{cor:so}
The least covering radius of $60$ rotations is $2r_{600}$. The
minimisers are exactly $A I B$ with $A,B\in\SO(3)$, where $I$ is the
icosahedral rotation group. For four rotations the least radius is
$2\pi/3$ and the same description holds with $I$ replaced by the
Klein four-group of the identity and the half-turns about three
mutually perpendicular axes.
\end{corollary}

\begin{proof}
The full lift of $I$ is the vertex set $\Gamma$ of the 600-cell, so
the 60-rotation case attains the bound from Corollary~\ref{cor:main}.
The four-rotation case follows by the same lift from the case $N=8$ of
Corollary~\ref{cor:count} (the eight-point theorem \cite{DLMZ}), since the
Klein four-group lifts to the vertices
$\{\pm1,\pm\mathbf i,\pm\mathbf j,\pm\mathbf k\}$ of the 16-cell.
In either equality case Corollary~\ref{cor:main} or
Corollary~\ref{cor:count} determines the lifted set up to $O(4)$.
If $U\in O(4)$, compose with left multiplication by
$\overline{U(1)}$ to fix $1$. The restriction to imaginary quaternions
is in $O(3)$. It is either a rotation or the negative of a rotation.
Rotations act by quaternion conjugation, and $q\mapsto\bar q$ negates
the imaginary subspace. It follows that $U$ has one of the forms
$q\mapsto a q b$ and $q\mapsto a\bar q b$ with $|a|=|b|=1$.
Each lifted group is closed under inversion $q\mapsto\bar q$.
Projecting therefore gives precisely the asserted two-sided translates,
which are isometric for $d_{\rm rot}$.
\end{proof}

\subsection*{Density under the lift}
Let $\nu$ be Haar probability on $\SO(3)$. This is the image under
$\rho$ of normalised spherical volume, since left and right
multiplication by unit quaternions are orthogonal maps. The inverse
image of a closed ball of radius $\alpha\in[0,\pi]$ is a pair of
antipodal caps of radius $\alpha/2$. The two caps are disjoint for
$\alpha<\pi$ and meet in a set of volume zero for $\alpha=\pi$.
Thus the density of a covering by $M$ such balls, defined as the sum
of their $\nu$-measures, is exactly that of the lifted covering,
\[
  \Delta_{\rm rot}(M,\alpha)=\frac{2M C(\alpha/2)}{2\pi^2}
       =\Delta(2M,\alpha/2).
\]
This identity also counts repeated balls with multiplicity.

\section{Density as the radius varies}\label{sec:density}

A comparison of densities at different counts requires more than the
decrease of $\Bnd(r)$. We must also account for the increasing cap
volume $C(r)$ in $D_3(r)=\Bnd(r)C(r)/(2\pi^2)$. Jones and McPartlon
\cite[preprint, Section 6, Conjecture 6]{JM} conjecture monotonicity
of the regular covering density in the dihedral angle. Since $\theta_*$
increases strictly with $r$, the next proposition gives this monotonicity
on $S^3$.

Proposition~\ref{prop:density} and Corollary~\ref{cor:main} have packing
counterparts due to Florian \cite[pp.~92--93]{Florian}. He proved that
the regular packing density $d_3(r)$ decreases strictly for
$0<r\le\arctan\sqrt2$ and that the inscribed balls of the cells of
$\{5,3,3\}$ give a densest packing among all counts from 4 to 120.

\begin{proposition}\label{prop:density}
The regular covering density $D_3(r)$ is strictly increasing on
$0<r<\pi/2$.
\end{proposition}

\begin{proof}
Use $s=\sin^2r$ as independent variable and let primes denote
$\dd/\dd s$. Write $g=1-s$, $u=1+2g$ and $v=1+8g$. Along the
regular family set
\[
  A=3\theta_*-\pi,\qquad c=2r-\sin 2r,\qquad L=L_*,\qquad V=V_* .
\]
Then $D_3=cA/V$ and $V'=LA'$ by \eqref{eq:schlafli}.
From $\cos\theta_*=(4g-1)/v$ and $\cos L=1-4s/3$ we obtain
\begin{equation}\label{eq:regular}
 A'=\frac{3\sqrt6}{v\sqrt{ug}},\qquad
 L'=\frac{\sqrt2}{\sqrt{su}},\qquad
 c'=2\sqrt{s/g},\qquad H=\frac{c'}{A'}=\frac{2v\sqrt{su}}{3\sqrt6}.
\end{equation}

We use an elementary observation twice. Suppose $\Phi,\Psi$ are
smooth for $s>0$ and vanish continuously at zero, with $\Psi'>0$.
If $\Phi'/\Psi'$ increases strictly, so does $\Phi/\Psi$.
Indeed $\Phi(s)/\Psi(s)$ is the average of $\Phi'/\Psi'$ on $(0,s)$
with weight $\Psi'$, using improper integrals at zero. It is strictly
less than $\Phi'(s)/\Psi'(s)$, so $(\Phi/\Psi)'(s)>0$.
First
\[
       \frac{(cA)'}{V'}=\frac{c+HA}{L}.
\]
Both $c+HA$ and $L$ also vanish at zero. It therefore suffices to
show strict increase of
\[
   J_1=\frac{(c+HA)'}{L'}
       =2\sqrt2\,s\sqrt{u/g}+\frac{P}{6\sqrt3}A,\qquad
   P=vu-16su-2sv=64g^2-20g-17 .
\]
Here $HA'=c'$ and $H'/L'=P/(6\sqrt3)$.

Put $D=128g-20$ and $Z=2+g+4g^2+128g^3$. Differentiating yields
\begin{equation}\label{eq:mono}
    6\sqrt3\,J_1'=A'\frac{Z}{g}-DA .
\end{equation}
In fact $P'=-D$ and the coefficient of $A'$ on the right is
\[
 P+4vu\left(1-\frac{s}{u}+\frac{s}{2g}\right)
    =P+12vg+\frac{2svu}{g}=\frac{Z}{g}.
\]
If $D\le0$, \eqref{eq:mono} is positive. For $D>0$ it suffices to
show $B>A$, where $B=A'Z/(gD)$. At $s=0$ the limits satisfy
\[
   A(0)=3\int_{1/3}^{1/2}\frac{\dd t}{\sqrt{1-t^2}}
         <\frac1{\sqrt3}<\frac{5\sqrt2}{12}=B(0).
\]
The difference $B-A$ increases with $s$ while $g>5/32$. To see this,
logarithmically differentiate $A'$ in \eqref{eq:regular}, obtaining
$A''/A'=8/v+1/u+1/(2g)$. Hence
\begin{align*}
 \frac{B'-A'}{A'} &=
 \frac{Z\big(8/v+1/u+3/(2g)+128/D\big)
                -(1+8g+384g^2)-gD}{gD}\\
 &=\frac{95232g^4+47424g^3+12672g^2-660g-120}
              {2g^2uvD^2}.
\end{align*}
The numerator is positive, since $g>5/32>1/7$ implies
$660g+120<(660\cdot7+120\cdot49)g^2<12672g^2$.
This proves $J_1'>0$ in the remaining range as well.
The two applications of the observation give the proposition.
\end{proof}

\begin{proof}[Completion of Corollary~\ref{cor:main}]
If $4\le N\le120$ and $r<\pi/2$, then
$\Bnd(r)\le N\le120=\Bnd(r_{600})$ forces $r\ge r_{600}$.
Consequently
\[
 \Delta(N,r)\ge D_3(r)\ge D_3(r_{600})=\Delta(120,r_{600}).
\]
Equality requires $r=r_{600}$ and then $N=120$ and the 600-cell
by Section~\ref{sec:equality}. For $r\ge\pi/2$ the density is at
least $N/2\ge2$. This is strictly greater than $D_3(r_{600})$,
since $\lim_{r\uparrow\pi/2}D_3(r)=2$ by the limits in the proof
of Corollary~\ref{cor:count} and $C(\pi/2)=\pi^2$.
\end{proof}

\noindent\textit{Remark on three caps.}
The same minimum holds if we include $N=3$. Such a covering has
density at least $3/2$ by Corollary~\ref{cor:count}. Since $1+4\sqrt2<3\sqrt5$,
we have $r_{600}<\pi/8$ and hence
\[
 \Delta(120,r_{600})<\Delta(120,\pi/8)
             =15-\frac{30\sqrt2}{\pi}<\frac32 .
\]
For the last inequality use $\pi<3.142<20\sqrt2/9$. The first bound
follows, for example, by truncating the two alternating series in
$\pi/4=\arctan(1/2)+\arctan(1/3)$ after degree nine.
Two antipodal hemispheres have density one.

\begin{corollary}\label{cor:rotdensity}
Among coverings of $\SO(3)$ by $2\le M\le60$ congruent balls in
the rotation angle metric, the least density is $\Delta(120,r_{600})$.
It is attained exactly for $M=60$, radius $2r_{600}$ and centres
$A I B$ with $A,B\in\SO(3)$.
\end{corollary}

\begin{proof}
A covering with common radius $\alpha$ lifts to $4\le 2M\le120$ caps
of radius $\alpha/2$ with the same density by Section~\ref{sec:rotations}.
Corollary~\ref{cor:main} gives the
bound and forces $2M=120$ and $\alpha/2=r_{600}$ in case of equality.
Corollary~\ref{cor:so} then gives precisely the sets $A I B$.
Conversely each such set covers at $2r_{600}$ and its lift attains
the minimum.
\end{proof}

\subsection*{The Euclidean constant}
The first derivative quotient in the proof of
Proposition~\ref{prop:density} gives
\[
 \lim_{r\downarrow0}D_3(r)=D_{\rm E}
 =\frac{3\sqrt3}{2}\bigl(3\arccos(1/3)-\pi\bigr),
\]
since $c/L\to0$ and $H/L\to3\sqrt3/2$. This is the Euclidean
simplex density \cite{CFR}. To see why the distinction between this
constant and the spherical comparison matters, put $w=2r_{600}$.
The inequality $\Delta(N,r_{600})\ge D_{\rm E}$ would imply only
$N\ge119$ by integrality, since
\[
 118.9599 < \frac{2\pi D_{\rm E}}{w-\sin w} < 118.9600 .
\]
For the rational bounds, recall $\theta_0=\arccos(1/3)$. Each entry
of $(w,\theta_0,\pi)$ lies between the corresponding entry of
\[
       (0.776279030,\ 1.230959417,\ 3.141592653)
\]
and that entry plus $10^{-9}$. To obtain these intervals, bound cosine
between its Taylor polynomials at zero of degrees 14 and 16, using
$\cos w=(3\sqrt5-1)/8$, $\cos\theta_0=1/3$ and
$\cos(\pi/3)=1/2$. Bound $\sin w$ between the degree 15 polynomial
at the lower endpoint and the degree 13 polynomial at the upper endpoint.
The alternating series bounds apply throughout. Substitution with
$1.7320508075<\sqrt3<1.7320508076$ and
$2.2360679774<\sqrt5<2.2360679775$ gives the displayed inequalities.

For $N>120$ the bound evaluated at $\Bnd^{-1}(N)$ is strictly below
$D_3(r_{600})$. The simplex comparison alone therefore leaves
L.~\FT's thinnest-covering conjecture undecided for those counts.

\end{document}